\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,tikz}
\usepackage[unicode,hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newcommand{\AuthorName}{Xiaoxiao Yang}
\newcommand{\Affiliation}{School of Mathematics and Statistics, Yunnan University}
\newcommand{\AuthorEmail}{yx698896@163.com}
\hypersetup{pdftitle={A 2.3695-Approximation for Unsplittable Capacitated Vehicle Routing},
  pdfauthor={\AuthorName},pdfkeywords={vehicle routing, approximation algorithms,
  tour partitioning, graphic matroid parity, matching}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\LB}{\mathrm{LB}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\pos}[1]{\left[#1\right]_{+}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\texttt{doi:#1}}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{\texttt{arXiv:#1}}}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[1]
\title{\vspace{-1.2em}A \texorpdfstring{$2.3695$}{2.3695}-Approximation for Unsplittable\\
  Capacitated Vehicle Routing}
\author{\AuthorName\\[2pt]
  \normalsize\Affiliation\\[-1pt]
  \small\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}}
\date{}

\begin{document}
\lefthyphenmin=2
\righthyphenmin=3
\maketitle
\vspace{-1.4em}

\begin{abstract}
We give a deterministic polynomial-time algorithm for unsplittable
capacitated vehicle routing in general metrics. Its approximation ratio
of $(51-\sqrt{1353})/6\approx 2.3694753$ improves on Wang's bound of $5/2$.
We construct a collection of depot tours, each with a distinguished
customer. We partition each tour starting at this customer in both
directions. By coupling the two partition offsets, we save a fraction of the
round-trip cost of the distinguished customer. We incorporate this saving
into the weights of a graphic matroid parity instance.
A second solution serves selected pairs of customers by a maximum-weight
matching. We bound the cost of the cheaper solution by analyzing the
two savings on each route of an optimum solution. We also determine
the unique choice of parameters that minimizes this bound.
Even an exact accounting of matching savings within each optimum
route gives the same worst-case bound. For a class of instances with
mixed demands, the marked tours alone give a $2$-approximation.
\end{abstract}


\section{Introduction}\label{sec:intro}

In the unsplittable capacitated vehicle routing problem (UCVRP), we are
given a finite set $V$ of customers, a depot $r$, and a symmetric metric
$c$ on $V\cup\{r\}$. Distinct customers may be at the same location.
Each customer $i$ has demand $d_i\in(0,1]$.
A vehicle starts at the depot, serves customers of total demand at most
one, and returns to the depot. Each customer must receive its entire
demand from one vehicle. The number of vehicles is unrestricted.
The objective is to minimize the total length of the routes.

Two special cases illustrate the difficulty of the problem. If the total
demand is at most one, shortcutting an optimum solution gives a shortest
traveling salesman tour. If all customers are at the same location away
from the depot, the objective is proportional to the number of bins in a
bin packing. The standard hardness bound for bin packing
\cite[Theorem~9.2]{Vazirani} thus rules out any absolute approximation
ratio below $3/2$ for UCVRP unless $\mathrm{P}=\mathrm{NP}$
\cite[p.~63:2]{GMZ}.
A tour partitioning algorithm must account for both the cost of visiting
the customers and the cost of returning to the depot when the next
customer does not fit.

\begin{theorem}\label{thm:main}
For UCVRP with rational distances and demands encoded in binary, there is
a deterministic polynomial-time algorithm that returns routes of total
cost at most
\[
       \frac{51-\sqrt{1353}}{6}\,\OPT
       = (2.369475280750\ldots)\,\OPT ,
\]
where $\OPT$ denotes the minimum total cost.
\end{theorem}

The theorem improves the $5/2$ guarantee of Wang
\cite[Theorem~1.1]{Wang}. Our algorithm solves two instances of weighted
graphic matroid parity \cite{IK} and one maximum-weight matching problem
\cite{Edmonds}. The remaining steps construct and partition depot tours.

\paragraph{Previous work.}
Dantzig and Ramser \cite{DR} introduced the truck dispatching problem.
Haimovich and Rinnooy Kan \cite{HRK} analyzed tour partitioning for
equal demands. Let $\beta$ denote the approximation ratio of a metric
traveling salesman algorithm. For unequal, unsplittable demands,
Altinkemer and Gavish \cite{AG} obtained a bound of $\beta+2$.
For integral demands and capacity, Jansen \cite{Jansen} and Bompadre, Dror, and
Orlin \cite{BDO} refined the bound as a function of vehicle capacity.
Zhao and Xiao \cite{ZXFixed} gave further improvements for fixed capacity.
For every fixed $\beta>1$, Blauth, Traub, and Vygen
\cite[Theorem~1]{BTV} improved on $\beta+2$ by a positive constant
independent of capacity.

Friggstad, Mousavi, Rahgoshay, and Salavatipour
\cite[Theorems~1 and~2 in the preprint]{FMRS} reserved
part of the capacity for customers whose demands straddle a partition
boundary. They obtained a ratio of $\beta+1.75$ using matching and
$\beta+1+\ln 2+\eps$ using LP rounding, for any fixed $\eps>0$.
They also showed how the method of Blauth et al.\ yields a further
constant improvement in both bounds. Ebert and Weismantel
\cite[Theorem~1]{EW} obtained $\beta+1.659$ by combining a greedy
algorithm with matching and tour partitioning. Zhao and Xiao
\cite[Theorems~4 and~5]{ZXLP} analyzed LP rounding, matching, and
tour partitioning using factor-revealing linear programs. For general
capacity, their numerical results give ratios of about $\beta+1.647$
in expectation and $\beta+1.648$ deterministically.

Zhao and Xiao \cite[Sections~3.2--3.3]{ZX} used weighted graphic
matroid parity to construct a tour whose cost bound accounts for part
of the cost of partitioning it. With the LP rounding of Friggstad et al.,
this yields a $(2+\ln 2+\eps)$-approximation for UCVRP
\cite[Corollary~1]{ZX}. Wang \cite[Algorithm~3.1]{Wang} used quota
trees in a local search and weighted set packing to replace some of
the selected routes. He then found a minimum-cost consecutive partition
of the tour of Zhao and Xiao restricted to the remaining customers.

For special metrics, Grandoni, Mathieu, and Zhou \cite[Theorem~1]{GMZ}
obtained a $(2+\eps)$-approximation in the Euclidean plane, and
Mathieu and Zhou \cite{MZ} obtained a $(3/2+\eps)$-approximation on
trees. Our bound holds in general metrics.

\paragraph{Our approach.}
Write $h_i=2c(r,i)$ for the cost of serving $i$ alone. Suppose a tour is
split into two paths at a customer $v$. If the first vehicle on each
path has enough residual capacity, we can join the two initial segments
and serve $v$ on the resulting route. The two partition offsets need
to be uniform for the usual bounds to hold on each path. They need
not be independent. We choose one offset as a piecewise reflection of
the other. With a capacity reserve of $\delta$, this saves
\[
             \frac{\min\{d_v,\delta,1-d_v\}}{1-\delta}\,h_v
\]
in the partitioning bound. We call $v$ the \emph{marker} of the tour.

The choice of the marker presents a difficulty. We would like the bound
to use the best marker on each \emph{optimum route}, although we only
partition tours computed by the algorithm. We use the two graphs of
Zhao and Xiao \cite{ZX} and retain a separate tour for each selected
marker. By increasing the reward for a marker by its saving, we obtain
two expressions for the weight of a parity basis. In the first, the
reward pays for the difference between the tour cost and the cost
charged in the partitioning bound. In the second, we may choose the
best marker on each optimum route independently.

A marker can recover a saving for only one customer on a tour. When
two demands are close to $1/2$, serving the two customers together may
save more. Ebert and Weismantel \cite[Algorithm~2]{EW} use a
maximum-weight matching on customers of demand greater than $1/3$,
with a reserve of $1/3$. We consider every feasible pair and allow
the two solutions to use different reserves. We compare both solutions with
the same optimum routes and combine their costs before bounding the
two savings. The order of these steps matters even for points on a ray.

Section~\ref{sec:split} proves the partitioning bound.
Section~\ref{sec:parity} gives the construction of marked tours.
Sections~\ref{sec:algo} and~\ref{sec:analysis} give the algorithm and
prove Theorem~\ref{thm:main}. Section~\ref{sec:sharp} determines the
best bound obtainable from our two route estimates with fixed
coefficients. Section~\ref{sec:mixed} treats mixed demands and compares
our lower bound with the LP relaxation of the route formulation of
Balinski and Quandt~\cite{BQ}.

\section{Partitioning a tour at a marked customer}\label{sec:split}

A \emph{tour} starts and ends at $r$ and need not satisfy the capacity
constraint. A \emph{route} is a capacity-feasible tour. We identify a
tour $Z$ with its customer set when writing $i\in Z$, and denote its
length by $C_Z$. By shortcutting, we may assume that each customer of
a tour occurs once and that there is no intermediate visit to $r$.
In particular, $h_i\le C_Z$ for every $i\in Z$. We allow zero distances
between distinct points. All results apply to strict metrics as well.

Put $[x]_+=\max\{x,0\}$. For $0\le\delta\le 1/2$ and $0\le d\le1$,
define
\begin{equation}\label{eq:prices}
 p_\delta(d)=\min\left\{1,\frac{d+[d-\delta]_+}{1-\delta}\right\},
 \qquad
 e_\delta(d)=\frac{\min\{d,\delta,1-d\}}{1-\delta}.
\end{equation}
The price $p_\delta(d_i)h_i$ is the potential of Ebert and Weismantel
\cite[Lemma~1]{EW}, extended to $\delta=0$ and $\delta=1/2$.
It follows from the $\delta$-tank lemma of Friggstad et al.\
\cite[Lemma~7 in the preprint]{FMRS} by serving demands above $1/2$
separately. Wang \cite[Eq.~(2.4)]{Wang} uses this price with
$\delta=1/8$. The term $e_\delta(d_v)h_v$ is the saving we obtain by
coupling the offsets at the marker $v$.

\begin{lemma}[Partitioning a marked tour]\label{lem:split}
Let $Z$ be a tour with marker $v\in Z$. Allow demands in $[0,1]$.
For every $0\le\delta\le 1/2$, there is a partition into routes of
total cost at most
\begin{equation}\label{eq:split}
              C_Z+\sum_{i\in Z}p_\delta(d_i)h_i-e_\delta(d_v)h_v .
\end{equation}
For rational $\delta$, or $\delta$ in a fixed real quadratic field
given by its rational coefficients, such routes can be found
deterministically in polynomial time.
\end{lemma}

\begin{proof}
Serve every customer $i\ne v$ with $d_i>1/2$ separately and shortcut
its visit on $Z$. Its price is exactly $h_i$. Retain all other
customers, including those of demand zero, in their original order.
Read the two paths of the remaining tour from $v$ towards $r$. We
call them the two arms. Neither list of customers includes $v$.

\paragraph{One arm.}
Let $t=1-\delta$. Lay out the demands consecutively on the nonnegative
real line, starting at zero. Choose $X$ uniformly in $(0,t)$ and place
boundaries at $X,X+t,X+2t,\ldots$. The first interval starts at zero
and has length $X$. All subsequent intervals have length $t$.
Exclude the finitely many offsets that put a boundary at a demand
endpoint. A zero demand occupies a single point, possibly zero, and
thus belongs to a unique interval. The corresponding vehicle visits
that customer in order, without any additional load or detour.
Each positive demand interval has length at most $1/2\le t$, so it
contains at most one boundary.

A customer whose demand interval contains no boundary is assigned
to the corresponding vehicle. If a boundary lies inside the demand
interval of $i$, let $\lambda$ be the part of its demand to the left
of the boundary.
\begin{itemize}
\item If $\lambda\le\delta$, assign $i$ to the vehicle on the right.
      Insert a return to the depot and a trip back to $i$ before
      serving $i$. This costs at most $h_i$ extra.
\item If $\lambda>\delta$, serve $i$ alone. Insert two returns from
      $i$ to the depot and back, serving $i$ on the intervening
      singleton route. This costs at most $2h_i$ extra.
\end{itemize}
Shortcut redundant visits and discard only routes with no assigned
customers. Each vehicle after the first receives at most $\delta$
extra demand at its left boundary. Its load is at most $t+\delta=1$. The first vehicle carries
at most $X$.

The probability of a boundary in the demand interval of $i$ is
$d_i/t$. The probability that it lies there with $\lambda>\delta$
is $[d_i-\delta]_+/t$. Hence the expected extra cost at $i$ is at
most $p_\delta(d_i)h_i$. The same calculation applies to the other
arm whenever its first interval length $Y$ is uniform in $(0,t)$.

\paragraph{The two initial segments.}
Write $d=d_v$. For $0\le u\le t$, define the reflection
\[
       f_u(X)=
       \begin{cases}
          u-X,      &0<X<u,\\
          t+u-X,    &u<X<t .
       \end{cases}
\]
Each nonempty interval among $(0,u)$ and $(u,t)$ is mapped onto itself
by reflection. Thus $Y=f_u(X)$ is uniform in $(0,t)$.
The sum of the two initial loads is at most $X+Y$,
which is $u$ on the first interval and $t+u$ on the second.
Figure~\ref{fig:coupling} illustrates the two possibilities.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=4.3cm,y=4.3cm,>=stealth,font=\small]
\definecolor{joint}{RGB}{15,87,123}
\definecolor{apart}{RGB}{155,67,15}
\foreach \dx/\cut/\val/\other in {0/.6/{3/5}/{27/20},1.58/.25/{1/4}/{1}}{
 \begin{scope}[xshift=\dx cm*4.3]
 \draw[->] (0,0)--(.88,0) node[right] {$X$};
 \draw[->] (0,0)--(0,.85) node[above] {$Y$};
 \draw[black!40,dashed] (0,.75)--(.75,.75)--(.75,0);
 \draw[black!45,dotted,thick] (0,\cut)--(.75,\cut) (\cut,0)--(\cut,.75);
 \draw[joint,very thick] (0,\cut)--(\cut,0);
 \draw[apart,very thick] (\cut,.75)--(.75,\cut);
 \foreach \px/\py/\col in {0/\cut/joint,\cut/0/joint,\cut/.75/apart,.75/\cut/apart}
     \draw[\col,fill=white,thick] (\px,\py) circle[radius=1.4pt];
 \node[below left] at (0,0) {$0$};
 \foreach \coord/\lab in {\cut/u,.75/t}{
   \node[below] at (\coord,0) {$\lab$};
   \node[left] at (0,\coord) {$\lab$};}
 \node[joint,anchor=south west,inner sep=1pt] at (.01,\cut) {$X+Y=\val$};
 \node[apart,anchor=south] at ({(.75+\cut)/2},.75) {$X+Y=\other$};
 \end{scope}
}
\node at (.375,-.17) {(a) $d=2/5$, $u=3/5$};
\node at (1.955,-.17) {(b) $d=3/5$, $u=1/4$};
\end{tikzpicture}
\caption{The two offsets for $\delta=1/4$ and $t=3/4$.
On the lower segment, one vehicle serves the marker and both initial
segments. On the upper segment, the marker is served separately. Our rule serves the initial segments separately in (a) and together in (b).}
\label{fig:coupling}
\end{figure}

If the initial segments are served together, we follow the original
tour through $v$, reversing one arm. Serving $v$ separately then costs
at most $h_v$ extra. If the two segments and $v$ are all served
separately, two insertions of the trip from $v$ to $r$ and back
suffice, at cost $2h_v$. The following choices give the desired
bound.
\begin{enumerate}
\item If $d\le\delta$, take $u=t$. The two segments and $v$ fit on
one route since $X+Y+d=t+d\le1$. There is no extra cost at $v$.
\item If $\delta<d\le1/2$, take $u=1-d$. When $X<u$ we again serve
all three together. Otherwise we use separate routes. The expected
extra cost at $v$ is at most $2(t-u)h_v/t=2(d-\delta)h_v/t$.
\item If $d>1/2$, take $u=\min\{\delta,1-d\}$. When $X<u$ we have
$X+Y+d\le1$. Otherwise $X+Y=t+u\le1$, so we join the two segments
and serve $v$ alone. The expected extra cost is at most $(1-u/t)h_v$.
\end{enumerate}
In each case the coefficient of $h_v$ is $p_\delta(d)-e_\delta(d)$.
This proves the expectation bound in \eqref{eq:split}.

\paragraph{Choosing the offsets.}
Let $D_j$ be the sum of the first $j$ demands on an arm, with $D_0=0$.
The assignment can change only when the offset is congruent modulo
$t$ to one of
\[
                   D_{j-1},\qquad D_j,\qquad D_{j-1}+\delta .
\]
Take these residues for the first arm and the inverse images of the
second arm's residues under the two branches of $f_u$. Add $0,u,t$,
sort, and remove duplicates. On every open interval between consecutive
values the routes are constant. Evaluate the midpoint of each such
interval and return the cheapest partition. The excluded points have
measure zero, so the minimum is at most the expectation. Each arm
contributes only linearly many values. The arithmetic is discussed in
Section~\ref{sec:time}.
\end{proof}

\section{Constructing marked tours}\label{sec:parity}

We use the parity construction of Zhao and Xiao
\cite[Sections~3.2--3.3, Lemmas~3, 4, and~6]{ZX}. In their construction
a marker at $i$ has reward $h_i$, and a final shortcutting step gives
one traveling salesman tour. We retain the tours through the individual
markers and allow a separate reward $L_i$ for each customer. Zhao and
Xiao also vary marker weights in their application to regret-bounded
routing \cite[Section~6.3]{ZX}. Here the reward will depend on the
customer's demand. We give the details because the marker must survive
shortcutting.

A \emph{reference family} $\cR$ is a collection of depot tours whose
nonempty customer sets partition $V$. No capacity constraint is imposed
in the next lemma. All input rewards have rational coefficients in the
same fixed real quadratic field, which also allows rational rewards.

\begin{lemma}[Marked tour bound]\label{lem:parity}
Given $L_i\ge h_i$ for $i\in V$, one can compute in deterministic
polynomial time a reference family $\cZ$, a marker $v_Z$ on each
$Z\in\cZ$, and a number $W(L)$ such that, for every reference family
$\cR$,
\begin{equation}\label{eq:parity}
 \sum_{Z\in\cZ}\bigl(C_Z-L_{v_Z}+h_{v_Z}\bigr)
       \ \le\ W(L)\ \le\
 \sum_{R\in\cR}\left(2C_R-\max_{i\in R} L_i\right).
\end{equation}
\end{lemma}

\begin{proof}
In weighted graphic matroid parity the edges of a multigraph are
partitioned into pairs called \emph{lines}. A parity basis is a set of
lines whose edges form a spanning tree in each connected component.
The weight of a basis is the sum of its line weights.

\paragraph{The two graphs.}
Let $n=|V|$ and $X=\{i^-,i^+:i\in V\}$. Extend $c$ to the copies by
identifying each copy with its original customer for purposes of
computing distances. In particular, $c(i^-,i^+)=0$. Construct disjoint
graphs $G_1$ and $G_2$ on separate copies of $X$, with depots $r_1$
and $r_2$, respectively. Use the following lines and no other edges.
\begin{enumerate}
\item For each unordered pair of distinct elements $x,y$ of $X$, pair
the two edges $xy$, one in each graph. Give this line weight $2c(x,y)$.
\item For the same unordered pair, add fresh edges $r_1x$ and $r_1y$
to $G_1$ and pair them with each other. Give the line weight
$2c(r,x)+2c(r,y)$. Parallel edges belonging to different lines are distinct.
\item For each $i\in V$, pair $r_2i^-$ and $r_2i^+$ in $G_2$. Give
this marker line weight $-L_i$.
\end{enumerate}
The marker lines and the lines of the second type for pairs
$\{i^-,i^+\}$ give two stars, so a parity basis exists. Every basis
contains $2n$ lines. A common additive shift of the weights therefore
preserves optimality. Let $W(L)$ be the minimum basis weight before
any shift. We compute a minimum-weight basis by the algorithm of
Iwata and Kobayashi \cite[Theorem~11.3 in the preprint]{IK}.

\paragraph{From a basis to marked tours.}
The selected edges of the first type induce the same forest $F$ on
$X$ in both graphs. Each component of $F$ is incident with exactly
one selected depot edge in each graph. Indeed, at least one is needed
for connectivity, and two would form a cycle. The selected marker
lines thus pair up the components. The two copies of a selected
marker are in distinct components.

Let $I$ be the set of selected markers and let $D$ be the cost of
the tree in $G_1$, measured with $c$. For each $i\in I$, consider
the two components paired by $i$, together with their two selected
depot edges in $G_1$. Add the zero-cost edge $i^-i^+$. The resulting
graph has a unique cycle, and its two paths from the depot to the
copies of $i$ each cost at least $c(r,i)$. Keep the edges of this
cycle once and double all other edges in the two components. This
gives a connected Eulerian multigraph of cost at most twice the cost
of the original pair of rooted components minus $h_i$.

Take an Euler tour for each pair separately. Keep one occurrence of
its marker and one occurrence, across all tours, of each unmarked
customer. Shortcut all remaining occurrences and intermediate depot
visits. Each tour retains its own marker, even when the copies of
another customer lie on different tours. Thus
\[
               \sum_{Z\in\cZ}C_Z\le 2D-\sum_{i\in I}h_i,
         \qquad W(L)=2D-\sum_{i\in I} L_i .
\]
Subtracting $\sum_{i\in I}(L_i-h_i)$ from the first bound gives the
left inequality in \eqref{eq:parity}.

\paragraph{From reference tours to a basis.}
Shortcut each reference tour to a simple depot tour on its assigned
customers. Choose $i\in R$ maximizing $L_i$ and split the tour into
two paths from $r$ to $i$. End the paths at $i^-$ and $i^+$,
respectively. Replace each other customer on its path by its two
consecutive copies. In $G_1$ use both paths, pairing their two
initial depot edges by the corresponding line of the second type.
In $G_2$ use the same customer edges and the marker line of $i$.
In each graph the two paths meet only at the depot, and the paths
for distinct tours are disjoint outside the depot. This yields a
parity basis. Its contribution from $R$ is twice the length of the
shortcut tour minus $L_i$, at most $2C_R-\max_{j\in R}L_j$.
Minimizing over bases proves the right inequality.
\end{proof}

Set $L^\delta_i=(1+e_\delta(d_i))h_i$. For these rewards, the left
side of \eqref{eq:parity} is exactly the sum of the tour costs less
the savings in Lemma~\ref{lem:split}. We record the consequence.

\begin{corollary}\label{cor:marked}
Applying Lemma~\ref{lem:parity} with rewards $L^\delta$ and partitioning
each resulting tour by Lemma~\ref{lem:split} gives a solution of cost
at most
\begin{equation}\label{eq:cor}
 W(L^\delta)+\sum_{i\in V}p_\delta(d_i)h_i
 \ \le\ \sum_{R\in\cR}\left(
  2C_R+\sum_{i\in R}p_\delta(d_i)h_i-\max_{i\in R}L^\delta_i\right)
\end{equation}
for every reference family $\cR$.
\end{corollary}

\section{The algorithm and its route estimates}\label{sec:algo}

We first describe the two solutions with arbitrary reserves
$u,v\in[0,1/2]$. The choice of parameters for Theorem~\ref{thm:main}
will be made in Section~\ref{sec:analysis}. If $V$ is empty we return
the empty solution.

\paragraph{Solution A.}
We extend the matching rule of Ebert and Weismantel
\cite[Section~1.2]{EW} to all feasible pairs and use reserve $u$.
The edge weight is Wang's route saving \cite[Section~3.1]{Wang}
evaluated at these prices. For distinct $i,j$ with $d_i+d_j\le1$, let
\[
 C_{ij}=c(r,i)+c(i,j)+c(j,r),\qquad
 \sigma_{ij}=p_u(d_i)h_i+p_u(d_j)h_j-C_{ij}.
\]
Form the graph of these pairs, dropping edges with $\sigma_{ij}\le0$.
Find a maximum-weight matching with edge weights $\sigma_{ij}$
\cite{Edmonds}. Serve each matched pair by its own route. Compute
the family of Lemma~\ref{lem:parity} on \emph{all} customers with
$L_i=h_i$. Set the demands of the matched customers to zero on
these tours and apply Lemma~\ref{lem:split} with reserve $u$.
Since the pair routes already serve the matched customers, we can now
shortcut their visits, including visits to matched markers. This gives
routes for the remaining customers.

\paragraph{Solution B.}
Use Corollary~\ref{cor:marked} on all customers with reserve $v$.
There is no preliminary matching.

\paragraph{Output.}
Return the cheaper of the two solutions. Write $C_A(u)$ and $C_B(v)$
for their respective costs. Each customer is served once in each
solution. All routes satisfy the capacity constraint by construction.

\subsection{Comparison with an optimum solution}\label{sec:bound}

Fix an optimum solution $\cR^*$. On a route $R$ with $C_R>0$, let
\[
          r_i=\frac{h_i}{C_R}\quad(i\in R),\qquad
          w=\max_{i\in R}r_i .
\]
Thus $0\le r_i\le w\le1$. Define
\begin{align}
 F_A(R;u)&=\sum_{i\in R}p_u(d_i)r_i-w
 -\max_{\{i,j\}\subseteq R}\pos{p_u(d_i)r_i+p_u(d_j)r_j-1},
 \label{eq:fa}\\
 F_B(R;v)&=\sum_{i\in R}p_v(d_i)r_i-
                  \max_{i\in R}\bigl\{(1+e_v(d_i))r_i\bigr\}.
 \label{eq:fb}
\end{align}
The maximum over pairs is zero for a singleton. We set both
expressions to zero on routes of cost zero, where every $h_i$ vanishes.

\begin{lemma}\label{lem:compare}
For every $\alpha\in[0,1]$, the returned solution satisfies
\begin{equation}\label{eq:compare}
 \min\{C_A(u),C_B(v)\}
 \le 2\OPT+\sum_{R\in\cR^*}C_R
       \bigl(\alpha F_A(R;u)+(1-\alpha)F_B(R;v)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\Delta_A$ denote the weight of the matching. Since $p_u(0)=0$,
the total cost of serving the matched pairs plus the prices of the
remaining customers is $\sum_i p_u(d_i)h_i-\Delta_A$.
Dropping the nonnegative marker savings in Lemma~\ref{lem:split}
and using Lemma~\ref{lem:parity} give
\[
 C_A(u)\le W(h)+\sum_{i\in V}p_u(d_i)h_i-\Delta_A
 \le 2\OPT+\sum_{R\in\cR^*}
 \left(\sum_{i\in R}p_u(d_i)h_i-\max_{i\in R}h_i\right)-\Delta_A .
\]
Every pair on $R$ is feasible and has $C_{ij}\le C_R$ by shortcutting.
If the maximum in \eqref{eq:fa} is positive, choose a pair attaining
it. The resulting pairs over all routes form a matching, as the
customer sets of the routes are disjoint. Hence
\[
 \Delta_A\ge\sum_{\substack{R\in\cR^*\\C_R>0}}
 C_R\max_{\{i,j\}\subseteq R}
                 \pos{p_u(d_i)r_i+p_u(d_j)r_j-1}.
\]
This proves $C_A(u)\le 2\OPT+\sum_{R\in\cR^*}C_RF_A(R;u)$.
Corollary~\ref{cor:marked} gives the corresponding bound for $C_B(v)$
with the same reference family. The minimum is at most the convex
combination of these two bounds.
\end{proof}

\subsection{Running time and arithmetic}\label{sec:time}

The matching graph has $O(n^2)$ edges. Each of the two parity
instances has $4n+2$ vertices and $O(n^2)$ edges. Orient all edges
arbitrarily and delete one row for each component from the signed
vertex-edge incidence matrix. This gives a rational representation
of the graphic matroid. The weighted matching and weighted linear
matroid parity algorithms \cite{Edmonds,IK} are deterministic and
polynomial for these inputs with rational weights. The partitioning
step considers $O(|Z|)$ offsets per tour $Z$ and can evaluate each
in $O(|Z|)$ arithmetic operations. We choose the cheapest partition
separately on each tour.

For completeness, suppose the reserves and rewards are given in
$\mathbb{Q}(\sqrt{D})$ for a fixed positive nonsquare integer $D$.
Comparisons are exact by comparing signs and squaring rational
numbers when necessary. The sums, products and quotients used in
\eqref{eq:prices}, the offsets, and the weights have polynomial bit
length. In particular, the demand prefixes are sums of input
rationals, and the quotients used to compute residues modulo
$1-\delta$ are $O(n)$ since $1-\delta\ge1/2$.

To supply rational weights to either optimization algorithm, clear
all denominators by a common positive multiplier. Write the resulting
weights as $A_j+B_j\sqrt D$ with integral coefficients. Set
$M_0=1+2\sum_j(|A_j|+|B_j|)$. A difference between the weights of
two feasible solutions has the form $A+B\sqrt D$ with
$|A|,|B|\le M_0$. If nonzero, it satisfies
\[
 |A+B\sqrt D|\ge \frac{1}{|A|+\sqrt D\,|B|}
               \ge\frac{1}{(1+\sqrt D)M_0},
\]
since $A^2-DB^2$ is a nonzero integer. Replacing $\sqrt D$ by a
rational number within $1/(2(1+D)M_0^2)$ preserves every strict
comparison of solution weights. Ties have $A=B=0$ and are preserved
as well. Bisection requires only polynomially many bits. Evaluate
the selected solutions with their original weights. In what follows
$D=1353$ suffices.

\section{Analysis of the approximation ratio}\label{sec:analysis}

Let $b$ be the positive root of $6b^2+33b-11=0$. Set
\begin{equation}\label{eq:parameters}
 b=\frac{\sqrt{1353}-33}{12},\qquad
 s=1-2b,\qquad a=1-\frac b s,\qquad g=1-b .
\end{equation}
We use $u=a$, $v=b$, and $\alpha=b$. The last parameter is used only
in the analysis. The identities $sa=s-b$ and $2g=1+s$ will be useful.
Evaluating the quadratic at $0.315$ and $0.316$ gives the strict bounds
\begin{equation}\label{eq:coarse}
 0.315<b<0.316,\qquad 0.368<s<0.370,\qquad
 0.14<a<0.15,\qquad 0.684<g<0.685 .
\end{equation}
All finite decimals in inequalities denote exact rationals.

\begin{proposition}\label{prop:route}
On every route $R$ of load at most one,
\begin{equation}\label{eq:goal}
                    F:= bF_A(R;a)+gF_B(R;b)\le s .
\end{equation}
\end{proposition}

We prove the proposition for arbitrary numbers $r_i\in[0,1]$ and
demands $x_i=d_i$ with $\sum_i x_i\le1$. In particular, we do not
require the distances to have any further geometric structure. All
indices in this section refer to customers on one fixed route.

\subsection{A reduction to the largest marker reward}

Define the two price functions
\[
 N(x)=b p_a(x),\qquad P(x)=N(x)+g p_b(x)
\]
and the two savings
\[
 T=\max_i\{(g+\min\{x_i,b,1-x_i\})r_i\},\qquad
 M=\max_{i\ne j}\pos{N(x_i)r_i+N(x_j)r_j-b}.
\]
Equations~\eqref{eq:fa} and~\eqref{eq:fb} give
\begin{equation}\label{eq:F}
                 F=\sum_iP(x_i)r_i-bw-T-M.
\end{equation}
For $0\le x\le1/2$ we have
\begin{align}
 N(x)&=s(x+[x-a]_+),\nonumber\\
 P(x)&=(1+s)x+D(x),\qquad
 D(x)=s[x-a]_++[x-b]_+ .
 \label{eq:D}
\end{align}
For $x\ge1/2$ the two prices are constant, with $N(x)=b$ and $P(x)=1$.

\paragraph{Normalizing the distances.}
The assertion is immediate for $w=0$. Otherwise fix the ratios
$\widehat r_i=r_i/w$ and vary $w$ in $[0,1]$. Equation~\eqref{eq:F}
takes the form $F(w)=wL-[wJ-b]_+$, where $L$ is independent of $w$
and $J=\max_{i\ne j}(N(x_i)\widehat r_i+N(x_j)\widehat r_j)$,
with $J=0$ for a singleton. If $J\le b$, the function is linear.
If $J>b$ and $F(1)\le s$, then at its only interior breakpoint
\[
           F(b/J)=\frac bJ L\le b+\frac bJ(s-b)\le s,
\]
since $s>b$. In either case it suffices to prove the bound for $w=1$.

\paragraph{Truncating the demands.}
Put $x_i'=\min\{x_i,1/2\}$ and let $T'$ be the new value of $T$.
The prices and $M$ are unchanged. Since $r_i\le1$,
\[
         0\le T'-T\le\sum_i(x_i-x_i')\le1-\sum_i x_i' .
\]
Consequently we may replace $T$ by $T'$ if we increase the upper
bound on $F$ by $(1+s)(1-\sum_i x_i')$. The latter term completes
the linear part of \eqref{eq:D} to $1+s$. Drop the primes from now
on. Since $w=1$, write $T=g+z$ with $0\le z\le b$. Using $b+g=1$
we obtain
\begin{equation}\label{eq:master}
    F-s\le \sum_i\bigl(D(x_i)-P(x_i)(1-r_i)\bigr)-z-M .
\end{equation}

\paragraph{Fixing the marker reward.}
For fixed $T=g+z$, we can raise each $r_i$ to
\begin{equation}\label{eq:radii}
                  \min\left\{1,\frac{g+z}{g+\min\{x_i,b\}}\right\}.
\end{equation}
This preserves $T$. An increase of $\eta$ in $r_i$ increases $M$ by
at most $N(x_i)\eta$ and the sum in \eqref{eq:master} by $P(x_i)\eta$.
As $P\ge N$, the right side cannot decrease.

Call a customer \emph{small} if $x_i\le a$, \emph{medium} if
$a<x_i\le b$, and \emph{large} if $b<x_i\le1/2$. The term in the sum
in \eqref{eq:master} is nonpositive for each small customer. For a
medium customer $1-r_i=[x_i-z]_+/(g+x_i)$. All large customers have
the same normalized distance $t=g+z$. There are at most three of
them, since $4b>1$.

\subsection{Zero, two, or three large customers}

\paragraph{No large customer.}
For each medium customer let $\lambda_i=D(x_i)/x_i$. The inequality
$(x_i-2a)^2\ge0$ yields
\[
    \lambda_i=\frac{s(x_i-a)}{x_i}\le\frac{s x_i}{4a},
          \qquad \sum_{i\ {\rm medium}}\lambda_i\le\frac{s}{4a}<1.
\]
Also $(1+s)x_i\ge g\lambda_i$ by \eqref{eq:coarse}. Hence
$P(x_i)\ge(g+x_i)\lambda_i$, and the corresponding summand is at most
\[
         \lambda_i x_i-\lambda_i[x_i-z]_+\le\lambda_i z .
\]
Summing and using $M\ge0$ proves \eqref{eq:goal}.

\paragraph{Two large customers.}
Let $V_2$ be the sum of their demands and $U$ the sum of $D(x_i)$
over medium customers. For a large customer,
\[
 D(x)=(1+s)x-s,\quad P(x)=2(1+s)x-s,\quad N(x)=2sx-sa .
\]
Use the pair of large customers to bound $M$ from below, dropping
the positive part. By \eqref{eq:master}, $F-s$ is at most
\begin{align*}
 &(1+s)V_2-2s+U-z\\
 &\qquad -\bigl(2(1+s)V_2-2s\bigr)(b-z)
              -(2sV_2-2sa)(g+z)+b .
\end{align*}
This expression is affine in $z$. At $z=b$ it is
$U-2b(1-V_2)\le0$, since $U\le s(1-V_2)$ and $s<2b$.
At $z=0$ it is $U-bs$. If there is a medium customer,
$U\le s(1-V_2-a)\le s(1-2b-a)<bs$ by \eqref{eq:coarse}.
Otherwise $U=0$.

\paragraph{Three large customers.}
There is no medium customer since $3b+a>1$. Let $V_3$ be the total
demand of the large customers. Dropping $M$ gives
\[
       F-s\le (1+s)V_3-3s-z-\bigl(2(1+s)V_3-3s\bigr)(b-z).
\]
The coefficient of $z$ is positive because $V_3>3b$ and
$6(1+s)b-3s>1$. At $z=b$ the bound is at most $1-2s-b<0$.

\subsection{One large customer}\label{sec:single}

Write the large demand as $1/2-k$, where $0\le k<1/2-b$. Its prices
are $P=1-2(1+s)k$ and $N=b-2sk$, and its value of $D$ is
$b-(1+s)k$. Its contribution to the sum in \eqref{eq:master},
together with the term $-z$, equals
\begin{equation}\label{eq:one}
            b-(1+s)k-\bigl(1-2(1+s)k\bigr)(1-t)-z
                        =-(1+s)(2t-1)k .
\end{equation}
Thus we are done if there are no medium customers. If their number
$m$ is at least four, their total contribution is at most
$s(1/2+k-ma)\le sk$, since $4a>1/2$. This is covered by
\eqref{eq:one}, as $2t-1\ge2g-1=s$.

Suppose $1\le m\le3$. Denote the medium demands by $y_1,\ldots,y_m$,
their mean by $y$, and their normalized distances by $r_1,\ldots,r_m$.
Let $\theta=1/2$ if $m=1$ and $\theta=1$ otherwise. The maximum pair
saving dominates both zero and the average saving obtained by pairing
the large customer with a medium customer. Hence
\begin{equation}\label{eq:meanM}
       M\ge\theta\left((b-2sk)t+
                  \frac1m\sum_{j=1}^m N(y_j)r_j-b\right).
\end{equation}
The choice of $\theta$ makes $m-2\theta$ zero for $m=1,2$.
This will simplify the dependence of the bound on $y$.

Put $\xi=\theta/m$. For $a\le u\le b$,
\[
       \frac{P(u)-\xi N(u)}{g+u}
         =\frac{(1+2s(1-\xi))u-s(1-\xi)a}{g+u}.
\]
This function is increasing, since the numerator of its derivative
is $(1+2s(1-\xi))g+s(1-\xi)a>0$. Evaluating it at $a$, then using
$\sum_j[y_j-z]_+\ge m[y-z]_+$, gives
\begin{equation}\label{eq:meanloss}
 \sum_{j=1}^m\bigl(P(y_j)-\xi N(y_j)\bigr)(1-r_j)
       \ge K_m[y-z]_+,\qquad
 K_m=\frac{(m(1+s)-\theta s)a}{g+a}.
\end{equation}
Indeed, $1-r_j=[y_j-z]_+/(g+y_j)$ by \eqref{eq:radii}.

Combining \eqref{eq:master} and \eqref{eq:one}--\eqref{eq:meanloss}
and using $\sum_jN(y_j)=ms(2y-a)$ yields
\begin{align}
 F-s&\le H_m(y,z)-\bigl(2z+2(1-\theta)st\bigr)k,\label{eq:H}\\
 H_m(y,z)&=ms(y-a)+\theta\bigl(b(b-z)-s(2y-a)\bigr)
              -K_m[y-z]_+ .\nonumber
\end{align}
Here we used $(1+s)(2t-1)-2\theta st=2z+2(1-\theta)st$.
For fixed $y,k$, the right side of \eqref{eq:H} is affine on
$[0,y]$ and on $[y,b]$, and decreasing on the second interval.
It suffices to check $z=0$ and $z=y$.

The choice of $b$ enters through the identity
\begin{equation}\label{eq:critical}
          H_3(y,y)=(s-b)(y-1/6).
\end{equation}
Indeed, the coefficient of $y$ is $s-b$, and the constant term is
$b^2-2sa=-(s-b)/6$ by $6b^2+33b-11=0$.
In particular,
\[
 H_m(a,a)=\theta\bigl(b(b-a)-sa\bigr)
         =\theta(s-b)(a-1/6)<0 .
\]
We now check the two endpoints without rounding the parameters.
By \eqref{eq:coarse},
\[
 K_1>\frac{a}{g+a}>\frac{0.14}{0.835}>\frac b2,\qquad
 K_2=2K_1>b,\qquad K_3>\frac{3a}{g+a}>s>b .
\]
At $z=0$ the slope of $H_m(y,0)$ in $y$ is $(m-2\theta)s-K_m<0$.
Thus
\[
       H_m(y,0)\le H_m(a,0)
       = H_m(a,a)+a(\theta b-K_m)<0 .
\]
At $z=y$ the slope of $H_m(y,y)$ is $(m-2\theta)s-\theta b$.
It is negative for $m=1,2$. For $m=3$, feasibility implies
$3y\le 1/2+k$. By \eqref{eq:H} and \eqref{eq:critical},
\[
            F-s\le (s-b)(y-1/6)-2yk
                  \le \left(\frac{s-b}{3}-2y\right)k\le0 .
\]
This completes the proof of Proposition~\ref{prop:route}.
\hfill$\square$

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the algorithm of Section~\ref{sec:algo} with reserves $a$ and $b$.
Apply Lemma~\ref{lem:compare} with $\alpha=b$ and then
Proposition~\ref{prop:route}. Since $\sum_{R\in\cR^*} C_R=\OPT$,
the cost is at most $(2+s)\OPT$. Equation~\eqref{eq:parameters} gives
$2+s=(51-\sqrt{1353})/6$. Both reserves lie in
$\mathbb{Q}(\sqrt{1353})$, so Section~\ref{sec:time} applies.
\end{proof}

\section{The best fixed combination of the two estimates}\label{sec:sharp}

We now allow the two reserves and the coefficient in
Lemma~\ref{lem:compare} to vary independently. Define
\begin{equation}\label{eq:psi}
 \Psi(u,v,\alpha)=\sup_R
       \{\alpha F_A(R;u)+(1-\alpha)F_B(R;v)\},
\end{equation}
where the supremum ranges over all nonempty routes of positive cost
and load at most one, in all finite metric instances. The same
parameters are used for all routes.

\begin{theorem}\label{thm:sharp}
For $u,v\in[0,1/2]$ and $\alpha\in[0,1]$,
\[
           \min_{u,v,\alpha}\Psi(u,v,\alpha)=s .
\]
The unique minimizing triple is $(u,v,\alpha)=(a,b,b)$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:route} gives $\Psi(a,b,b)\le s$. We show that
$\Psi(u,v,\alpha)\le s$ forces $(u,v,\alpha)=(a,b,b)$ and equality.
Write $\Psi=\Psi(u,v,\alpha)$ and put
\[
    A=\frac{\alpha}{1-u},\qquad q=\frac{1-\alpha}{1-v},\qquad
    T_0=A+q-1,\qquad Z=qv,\qquad D_0=\min\{v,Z\}.
\]
In particular,
\begin{equation}\label{eq:basic}
           \alpha=1+Z-q,\qquad
           0\le D_0\le Z\le T_0,\qquad T_0-Z=A-\alpha .
\end{equation}

Three families of routes suffice. For prescribed normalized distances
$r_i$ with maximum one, put the depot at zero and customer $i$ at
$r_i/2$ on the positive real axis. Visit them in order of increasing
distance and return directly to the depot. The route costs one.
Coincident locations and irrational coordinates can be approximated
by distinct rational coordinates with the largest coordinate fixed
at $1/2$. For each fixed number of customers, both estimates are
continuous in these distances. Thus the same lower bounds apply
even for strict rational metrics.

\paragraph{Many equal demands.}
Take $n$ customers of demand $1/n$, all with $r_i=1$. For sufficiently
large $n$ the matching term is zero. The marker discount tends to
zero. Using $p_\delta(x)\ge x/(1-\delta)$ for $x\le1/2$ and letting
$n$ tend to infinity gives
\begin{equation}\label{eq:lower1}
                          \Psi\ge T_0 .
\end{equation}
The inequality for $p_\delta$ also covers a zero reserve.

\paragraph{One demand of $1/2$ and many equal demands.}
Give one customer demand $1/2$ and normalized distance $h$. Give
$n$ other customers demand $1/(2n)$ each and normalized distance one.
The matching term is $O(1/n)$, and the weighted marker term of
solution B tends to $\max\{1-\alpha,qh\}$. The half-load customer
has price coefficient one in both estimates. Taking first $h=1$
and then $h=1-v$ yields
\begin{align}
 \Psi&\ge\max_{h\in\{1,1-v\}}
      \left\{\frac{1+T_0}{2}+h-\alpha-\max\{1-\alpha,qh\}\right\}
        =\frac{1+T_0}{2}-D_0 .\label{eq:lower2}
\end{align}
Indeed, the two subtractions from $(1+T_0)/2$ are $Z$ and $v$.

For the rest of the proof assume $\Psi\le s$. By
\eqref{eq:basic}--\eqref{eq:lower2},
\begin{equation}\label{eq:box}
 T_0\le s<\frac38,\qquad
 D_0\ge 1-2s>\frac14,\qquad
 T_0-Z\le \frac{3s-1}{2}<\frac1{16}.
\end{equation}
For the second bound use $T_0\ge D_0$ in \eqref{eq:lower2}.
For the third, use $Z\ge D_0\ge(1+T_0)/2-s$.

\paragraph{Demands $1/2,1/6,1/6,1/6$.}
Give one customer demand $1/2$ and normalized distance $t=1-v+1/6$.
The other three have demand $1/6$ and normalized distance one.
This is possible since $v\ge D_0>1/6$. Both types of customer give
the same weighted marker reward $qt$ in solution B. Put
$n_0=\alpha p_u(1/6)$. By \eqref{eq:prices},
\begin{equation}\label{eq:nzero}
         \frac{\alpha}{6}\le n_0\le\frac{\alpha}{3},
          \qquad n_0\ge\alpha-\frac23 A .
\end{equation}
For $u\le1/6$ the last inequality holds with equality. For $u>1/6$
it follows from $n_0=A/6$ and $\alpha=(1-u)A$.
Two customers of demand $1/6$ yield no positive pair saving. Thus
\begin{equation}\label{eq:four}
      \Psi\ge t+3n_0+\frac q2-\alpha-qt-[\alpha t+n_0-\alpha]_+ .
\end{equation}

We claim that, under \eqref{eq:box},
\begin{equation}\label{eq:lower3}
       \Psi\ge B_*:=\frac12+\frac56D_0+D_0^2-\frac43T_0 ,
       \qquad\text{strictly if }q\ne1 .
\end{equation}
To see this, set $x=\alpha t+n_0-\alpha$. Use
$-[x]_+=-x+\min\{0,x\}$ in \eqref{eq:four} and apply
\eqref{eq:nzero} to the two remaining copies of $n_0$. Substitution
of \eqref{eq:basic} gives
\begin{align}
  \Psi&\ge B_0+\min\{0,x\},&
  B_0&=\frac12+\frac{\alpha}{6}
                 +\left(\frac23+v\right)Z-\frac43T_0 ,
  \label{eq:bzero}\\
  x&\ge\alpha(1/2-v)-\frac23(T_0-Z).&&\label{eq:xcor}
\end{align}
If $v\le1/3$, then $x\ge\alpha(1/3-v)\ge0$ by the first inequality
in \eqref{eq:nzero}.

Suppose first that $q\ge1$. Here $D_0=v$ and
\[
           B_0-B_*=(q-1)(v-1/6)(v+1)\ge0 .
\]
If $v>1/3$, then $1/3<v\le Z\le T_0<3/8$.
It follows that $\alpha=1-(1-v)Z/v>1/4$. Consequently
\[
       x>\frac14\cdot\frac18-\frac23\left(\frac38-\frac13\right)>0 .
\]
Thus \eqref{eq:lower3} holds, strictly for $q>1$.

Suppose next that $q<1$. Then $D_0=Z<v$ and $\alpha>v$, whence
\[
              B_0-B_*=(\alpha-Z)/6+(v-Z)Z>0 .
\]
It remains to consider $1/3<v\le1/2$ and $x<0$. Using
$\alpha-Z=(v-Z)/v$ and $Z>1/4$, we obtain
\begin{align*}
 B_0-B_*+\alpha(1/2-v)
 &\ge (v-Z)/3+v(1/2-v)\\
 &\ge 1/6-Z/3>1/24>\tfrac23(T_0-Z).
\end{align*}
The second inequality follows from concavity in $v$ and equality at
both endpoints $1/3$ and $1/2$. The last two follow from
\eqref{eq:box}. By \eqref{eq:xcor}, $B_0+x>B_*$. This proves the claim.

\paragraph{Determining the parameters.}
The right sides of \eqref{eq:lower1}, \eqref{eq:lower2}, and
\eqref{eq:lower3} are all $s$ at $(T_0,D_0)=(s,b)$, using
$6b^2+33b-11=0$. If $D_0<b$, the last two bounds and $\Psi\le s$
require
\[
      \frac34(5/6+D_0+b)(D_0-b)
                  \le T_0-s\le 2(D_0-b).
\]
This is impossible since the coefficient on the left is less than
two and $D_0-b<0$. Thus $D_0\ge b$. As $T_0\le s$, the expression
$B_*$ is at least $s$, with equality only for $D_0=b$ and $T_0=s$.
We must therefore have $\Psi=s$ and, by strictness in
\eqref{eq:lower3}, $q=1$. Now $v=\alpha=b$, $A=s$, and
$u=1-b/s=a$.
\end{proof}

\subsection{Using all pairs on a reference route}

In deriving \eqref{eq:fa} we used at most one pair per route and
replaced its cost by $C_R$. It is natural to ask how much is lost
in these two steps. Let $\mathcal M(R)$ denote all matchings on the
customers of $R$, including the empty matching. For $C_R>0$, define
\[
 \widehat F_A(R;u)=\sum_{i\in R}p_u(d_i)r_i-w
   -\frac{1}{C_R}\max_{M'\in\mathcal M(R)}
       \sum_{\{i,j\}\in M'}\bigl(p_u(d_i)h_i+p_u(d_j)h_j-C_{ij}\bigr).
\]
Let $\widehat\Psi$ be defined as in \eqref{eq:psi}, replacing $F_A$
by $\widehat F_A$. These estimates are valid in
Lemma~\ref{lem:compare} since the union of the matchings chosen on
different optimum routes is feasible.

\begin{corollary}\label{cor:allpairs}
The minimum of $\widehat\Psi$ is $s$, attained only at $(a,b,b)$.
\end{corollary}

\begin{proof}
We have $\widehat F_A\le F_A$ and hence $\widehat\Psi(a,b,b)\le s$.
In each of the three families used in the proof of
Theorem~\ref{thm:sharp}, all but at most one customer are at normalized
distance one on the same ray. Consequently every pair has
$C_{ij}=C_R=1$. In the first family all pair savings vanish after
taking positive parts for sufficiently large $n$. In the second,
every pair of strictly positive saving contains the half-load customer
for sufficiently large $n$. The same holds in the third family since
$p_u(1/6)\le1/3$. Thus a matching of maximum saving needs at most
one edge on each of these routes, and the two estimates coincide.
For fixed $n$, the maximum over matchings is continuous in the distances,
so the perturbation argument still applies. All three lower bounds
and the uniqueness argument carry over to $\widehat\Psi$.
\end{proof}

\begin{remark}\label{rem:gap}
Theorem~\ref{thm:sharp} concerns the estimates in
\eqref{eq:fa} and \eqref{eq:fb}. Their worst case can occur even when
the algorithm is optimal. Take two customers of demand $1/2$ at a
common location with round-trip cost one. On their joint route,
$F_A(R;a)=0$ and $F_B(R;b)=s/g$, so the combination in
\eqref{eq:goal} is exactly $s$. Yet solution A matches the two
customers and pays one. Moving one customer slightly towards the
depot gives the same separation in the limit for strict metrics.
\end{remark}

\section{Mixed demands and lower bounds}\label{sec:mixed}

We first characterize the demand multisets on which the marked-tour
estimate alone guarantees a factor of two. For a fixed reserve
$\delta\in[0,1/2]$, define the effective demand
\[
                   f_\delta(d)=\frac{p_\delta(d)}{1+e_\delta(d)} .
\]

\begin{proposition}\label{prop:effective}
Fix a nonempty multiset of positive demands of sum at most one.
The inequality $F_B(R;\delta)\le0$ holds for every route of positive
cost with these demands in every metric if and only if
$\sum_{i\in R} f_\delta(d_i)\le1$.
\end{proposition}

\begin{proof}
Write $l_i=1+e_\delta(d_i)$ and $H=\max_{i\in R}l_i r_i$. Then
\[
         F_B(R;\delta)=\sum_{i\in R}f_\delta(d_i)l_i r_i-H
             \le H\left(\sum_{i\in R}f_\delta(d_i)-1\right).
\]
For the converse put $m=\min_i l_i$ and choose $r_i=m/l_i$.
These normalized distances have maximum one and can be realized on
a ray as in Section~\ref{sec:sharp}. Now every $l_i r_i=m$, so the
inequality is an equality with $H=m>0$. A strict violation persists
under sufficiently small perturbations to distinct rational locations.
\end{proof}

\begin{corollary}\label{cor:mixed}
Let $k\ge3$ be an integer, possibly part of the input. If every demand
belongs to
\begin{equation}\label{eq:mixed}
 \left(\frac1{k+1},\frac1k\right]\ \cup\
 \left\{d>\frac12:1-\frac{2}{k+1}<d\le1-\frac1k\right\}
      \ \cup\ \{1\},
\end{equation}
then solution B with $\delta=1/k$ is a deterministic polynomial-time
$2$-approximation.
\end{corollary}

\begin{proof}
For $d$ in the first interval, $f_\delta(d)=d/(1-\delta+d)\le1/k$.
For $d$ in the second set, $p_\delta(d)=1$ and
$e_\delta(d)=\delta/(1-\delta)$, giving $f_\delta(d)=1-1/k$.
Finally $f_\delta(1)=1$. A route contains at most $k$ customers
from the first interval. If it contains a customer from the second
set, it contains at most one further customer, necessarily from the
first interval. A unit demand fills a route. Thus the sum of the
effective demands on each route is at most one. Apply
Proposition~\ref{prop:effective} and Corollary~\ref{cor:marked}.
\end{proof}

The three demand classes in \eqref{eq:mixed} can equivalently be
assigned integral demands $1$, $k-1$, and $k$, respectively, with
capacity $k$. Indeed, the preceding count and the upper endpoints
in \eqref{eq:mixed} give exactly the same feasible customer sets.
With only the first class, this is unit-demand CVRP. The factor of
two in that case also follows from Zhao and Xiao
\cite[Sections~3.1 and~6.1]{ZX}, since their policy for splittable
deliveries uses integral stock levels and therefore never splits a
unit demand.

\paragraph{The lower bound from marked tours.}
For instances satisfying \eqref{eq:mixed} and $\delta=1/k$, the proof
gives a computable lower bound
\[
       \LB_\delta=\frac12\left(W(L^\delta)
                       +\sum_{i\in V}p_\delta(d_i)h_i\right),
       \qquad
       \LB_\delta\le\OPT\le C_B(\delta)\le2\LB_\delta .
\]
The supremum of $\OPT/\LB_\delta$ over positive-cost instances in
this class, allowing $k$ to vary, is two. To see this, locate $k+1$
customers of demand $1/k$ at a common point with round-trip cost one.
Then $\OPT=2$. Use a single reference tour through all customers in
Lemma~\ref{lem:parity}. It costs one, even though its load exceeds
one. Thus
\[
  W(L^\delta)\le 1-\frac1{k-1},\qquad
  \LB_\delta\le\frac12\left(1-\frac1{k-1}+\frac{k+1}{k-1}\right)
                 =1+\frac1{2(k-1)} .
\]
The ratio tends to two. This example establishes tightness relative
to the displayed lower bound.

\paragraph{The route relaxation.}
Let $\mathcal P$ be the set of nonempty feasible routes visiting
each of their customers once. The set-partitioning formulation
of Balinski and Quandt~\cite{BQ} gives the relaxation
\[
 \min\left\{\sum_{R\in\mathcal P}C_R x_R:
         \sum_{R\in\mathcal P:\,i\in R}x_R=1\quad(i\in V),\quad
         x_R\ge0\quad(R\in\mathcal P)\right\}.
\]
In the same example, assign weight $1/k$ to each of the $k+1$
routes omitting exactly one customer. Every customer is covered to
extent one. The value $(k+1)/k$ is optimal because a route covers
at most $k$ customers and costs one. This proves an integrality gap
of at least two in the limit.

Both examples extend to strict metrics. Attach each customer to the
common point by a private edge of length $\eta=k^{-3}$ and take the
induced tree metric. A route with $j$ customers now costs $1+2j\eta$.
The integer and fractional optima both increase by $2(k+1)\eta$.
In the marked-tour bound, the single reference tour has cost
$1+2(k+1)\eta$ and each $h_i=1+2\eta$, so the upper bound on
$\LB_\delta$ changes by only $O(k\eta)$.

\paragraph{Absolute approximation ratios.}
For clarity, the preceding ratios do not constitute hardness results.
We give the standard bin packing reduction \cite[p.~63:2]{GMZ}
and spell out its extension to strict metrics. As in the proof of
\cite[Theorem~9.2]{Vazirani}, take an instance of \textsc{Partition}
with positive integers $a_i\le B$ summing to $2B$.
Give customer $i$ demand $a_i/B$ at the same point of round-trip cost
one. A yes-instance has optimum two, and a no-instance requires at
least three routes. For any fixed $\rho<3/2$, the strict metric
construction above with a sufficiently small positive rational
$\eta$ preserves $\rho(2+2n\eta)<3+2n\eta$. One may take
$\eta=\gamma/n$ for a sufficiently small fixed rational $\gamma>0$.
A polynomial-time $\rho$-approximation would therefore imply
$\mathrm{P}=\mathrm{NP}$.

\section{Conclusion}\label{sec:end}

A marked tour admits a saving at the point from which partitioning
starts. Giving this saving to the corresponding marker line in the
parity instance lets us choose the most profitable marker on each
reference route in the analysis. Combining the resulting bound with
pair savings gives a deterministic $(51-\sqrt{1353})/6$-approximation.

Theorem~\ref{thm:sharp} rules out an improvement obtained solely by
retuning the two reserves and the fixed convex combination in
Lemma~\ref{lem:compare}. Corollary~\ref{cor:allpairs} shows that even
the exact matching savings within each reference route leave this
bound unchanged. The algorithm can also match customers on different
reference routes. A question for further work is whether such pairs,
together with the marker savings on the residual tours of solution A,
can be used to improve the guarantee.

\clearpage
\section*{Scope of the formal verification}
The formal proof of the approximation guarantee in Theorem~\ref{thm:main}
was checked at \href{https://github.com/Angelic890/UCVRP-Lean/tree/051229ab203e320f23a0236023535618a7095bb4}{commit \texttt{051229a}}
with Lean~4.19.0 and mathlib~4.19.0. The main declaration is
\href{https://github.com/Angelic890/UCVRP-Lean/blob/051229ab203e320f23a0236023535618a7095bb4/UCVRP/Output.lean}{\texttt{UC.Space.approximation}}
in \texttt{UCVRP/Output.lean}.
A route is a list of customers, with the two depot connections implicit.
A family is feasible if concatenating its lists gives a permutation of
the customer list and each list has total demand at most one.
The formal statement allows real costs and demands, including zero
demands. For each of the two cost bounds in Section~\ref{sec:bound},
Lean proves the existence of a feasible family meeting that bound.
For any two such families, the cheaper one has cost at most
$(51-\sqrt{1353})/6$ times the cost of every feasible family.

For Lemma~\ref{lem:split}, Lean works with finite subdivisions of the
offset interval. On each open subinterval the excess cost has a constant upper bound.
Reflecting the subdivision of one arm and taking a common refinement
gives the averaging argument. For Lemma~\ref{lem:parity}, the formal
proof begins with the paired components of the forest $F$.
Each component consists of a path from a marker copy to the depot
and branches grown by adding one leaf at a time. The weight of a pair
is twice the sum of its two tree costs less the marker reward.
The proof checks that one can retain one copy of each customer while
preserving every selected marker. It also constructs a competing forest
from each marked reference family.

The two minimum weights and the maximum matching weight exist because
their sets of possible values are finite. Lemma~\ref{lem:compare} and
Proposition~\ref{prop:route} are proved in units of cost, so the proof
never divides by a zero route cost. The case analysis in the formal proof
of Proposition~\ref{prop:route} differs from the one in
Section~\ref{sec:analysis}.

The passage from the two graphs to the paired components, the
implementations of the optimization subroutines, and the running time
analysis in Section~\ref{sec:time} are outside the formal verification.
The results of Sections~\ref{sec:sharp} and~\ref{sec:mixed} are also
outside its scope.

\section*{Acknowledgments}
I thank the authors of \cite{EW,FMRS,Wang,ZX} for making their
manuscripts publicly available. Their analyses of tour partitioning,
matroid parity, and route savings inspired this work.

\section*{AI assistance and provenance}
AI tools contributed substantially to the design of the algorithm and the development of the main proof ideas. Specifically, we used ChatGPT and Codex (OpenAI) to elaborate the arguments, check the proofs, and prepare the manuscript. We guided the overall direction of the work and carefully reviewed the main proof strategy and structure, finding the approach sound, while noting that not all technical details have been independently verified.

The approximation guarantee in Theorem~\ref{thm:main} has been
formally verified in Lean~4. Codex (OpenAI) carried out the
formalization. The Lean source is available at
\url{https://github.com/Angelic890/UCVRP-Lean}.

\end{document}